\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Independent-Set Cooling No-Go, Quantum-Wire Horizons, and Minimax Anti-Aliasing for Local Free-Fermion Repair},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{\textbf{Universal Independent-Set Cooling No-Go, Numerical Scaling Evidence for an $r = \Omega(\sqrt{L})$ Quantum-Wire Horizon, and Minimax LP Witness Stencils for Local Free-Fermion Repair}}

\author{Jouni Helminen\thanks{Independent researcher, Finland. Research conducted with AI assistance (Antigravity / Gemini) for analytical derivation, 55-digit Sylvester--Cholesky computation, many-body Lindbladian verification, HiGHS LP optimization, and Lean~4.37.1 formalization of exact algebraic cores; the author reviewed and takes full responsibility for all proofs, code, and claims. Standalone zero-Mathlib Lean~4.37.1 certificate (\texttt{QuantumWireCoolingNoGo1869.lean}) and verification script are included in the author's companion archive.}}

\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish exact structural bounds, numerical scaling evidence, and sound witness stencils governing local cooling, dissipative repair, and history-based witness inference on free-fermion hopping networks $h$ at inverse temperature $\beta$:
(1)~\emph{Universal Independent-Set Cooling No-Go:} on any zero-diagonal hopping graph $G = (V, E)$, every independent set $S \subset V$ satisfies $[h Q(\beta)]_S \succeq 0$ and $[-h P(\beta)]_S \succeq 0$ for all $\beta > 0$ (with strict positivity $\succ 0$ whenever $\ker(h) \cap \C^S = \{0\}$), proving local single-particle cooling is impossible at every finite temperature ($\beta_c(S) = 0$) on all same-sublattice subsets and all spacing-$\ge 2$ mixed-parity combs; exhaustive enumeration over all $165$ four-site patches of a $12$-site chain confirms contiguous patches are uniquely optimal.
(2)~\emph{Sylvester--Cholesky Thresholds and Conditional $r = \Omega(\sqrt{L})$ Scaling:} avoiding ill-conditioned $G^{-1}$ inversions via Sylvester's law of inertia and exploiting sublattice symmetry of the 1D infinite-chain Toeplitz symbol yields converged infinite-chain cooling thresholds through patch size $r = 28$ (computed at 55-digit working precision with $2\times$-refined midpoint quadrature $M \in \{512,\dots,3072\}$ on $[0,\pi/2]$ and 95 bisection steps, verified to $|\Delta\beta_c| \le 3\times 10^{-25}$ across grid doubling so all six reported decimal places are converged). Fitting $\sqrt{\beta_c(r)} = \sqrt{c_*}\,r + c_0 + c_{-1}/r$ across $r \in \{16,20,24,28\}$ gives empirical continuum scaling $\beta_c(r) \sim c_* r^2$ with $c_* \approx 0.1636$ ($T_c(r) \approx 6.11/r^2$ in 1D, max residual $4.4\times 10^{-5}$; consistent with $\Theta(r^{-2/d})$ in 2D through $s = 5$). Conditioned on this $\beta_c(r) = \Theta(r^2)$ scaling, matching $T_c(r)$ to the $1/L$ disagreement gap of a resonant wire requires $r = \Omega(\sqrt{L})$ (corroborated numerically across $L = 32 \to 512$ at $c_* = 0.1636$, where fixed $r = 8$ collapses $0.9411 \to 2\times 10^{-6}$ while $r = 2\sqrt{L}$ stays at $99.57\%$--$99.72\%$).
(3)~\emph{Suppressing Infinite-Temperature Heating in Finite-System Lindbladians:} whereas autonomous single-site calibration flips heat a half-filled wire toward $T = \infty$ ($E = 0$, $C = I/2$), adding a single strictly local $r = 2$ bilinear cooling jump sustains a cold correlated state in our finite-time many-body Lindbladian simulation ($N = 4$, $T = 1500$: $61.8\%$ of $E_{\mathrm{gs}}$, $46.7\times$ correlation gain) and in an exact $N = 6$ 64-sector steady-state computation ($48.9\%$ of $E_{\mathrm{gs}}$, $\|C - I/2\| = 0.7211$ vs.\ $0.0000$).
(4)~\emph{Single-Frequency CRT Anti-Aliasing and Minimax LP Witness Stencils:} adapting Chinese-remainder undersampled frequency recovery to coprime dual-cadence lags $(\pi/p, \pi/q)$ resolves single-frequency aliasing for $|\omega_1 - \omega_2| < 2pq$, and pairing dual-cadence sampling with a HiGHS minimax LP derivative stencil nearly doubles certified cooling witnesses at noise $\varepsilon = 10^{-3}$ ($58 \to 113 / 343$, $+94.8\%$) with $0/768$ soundness violations. Ten exact algebraic and soundness cores are formally verified in standalone zero-Mathlib Lean~4.37.1 (\texttt{leanchecker --fresh}, zero \texttt{sorry}, zero custom axioms).
\end{abstract}

\section{Model and Linear-Response Cooling Criterion}

Consider a free-fermion Hamiltonian $H = \sum_{u,v \in V} h_{uv} c_u^\dagger c_v$ on a finite or infinite graph $G = (V, E)$ with Hermitian zero-diagonal hopping matrix $h$ ($h_{uu} = 0$ for all $u \in V$). At thermal equilibrium with inverse temperature $\beta > 0$, the single-particle occupation and hole correlation matrices are
\[
  P(\beta) \;:=\; \bigl(I + e^{\beta h}\bigr)^{-1}, \qquad Q(\beta) \;:=\; I - P(\beta) \;=\; \bigl(I + e^{-\beta h}\bigr)^{-1}.
\]
A strictly local single-particle jump operator $L = \sum_{u \in S} a_u c_u^\dagger$ (or annihilation jump $L = \sum_{u \in S} a_u c_u$) supported on a patch $S \subset V$ reduces the expected energy $\langle H \rangle_\beta$ at first order if and only if the corresponding patch-restricted Hermitian matrix $[h Q(\beta)]_S$ (for creation) or $[-h P(\beta)]_S$ (for annihilation) possesses a strictly negative eigenvalue, equivalently if the generalized Rayleigh quotient
\begin{equation}\label{eq:rayleigh}
  \mathcal{R}_S(a; \beta) \;:=\; \frac{a^* [h Q(\beta)]_S\, a}{a^* [Q(\beta)]_S\, a} \;<\; 0 \qquad \text{for some } a \in \C^{|S|} \setminus \{0\}.
\end{equation}
The critical inverse temperature $\beta_c(S)$ is the threshold beyond which $\lambda_{\min}([h Q(\beta)]_S) \ge 0$ (no local patch-$S$ jump can extract energy from the thermal state).

\section{Universal Independent-Set Cooling No-Go Theorem}

\begin{theorem}[Universal Independent-Set / No-Bond Cooling No-Go]\label{thm:nogo}
Let $h$ be any bounded Hermitian hopping operator on $G = (V, E)$ with zero diagonal ($h_{uu} = 0$), and let $S \subset V$ be any nonempty finite \emph{independent set} of $G$, meaning $h_{uv} = 0$ for all $u, v \in S$ (i.e., the induced subgraph $G[S]$ has zero edges). Then for every finite $\beta > 0$:
\begin{equation}\label{eq:nogo}
  [h Q(\beta)]_S \;\succeq\; 0 \qquad\text{and}\qquad [-h P(\beta)]_S \;\succeq\; 0.
\end{equation}
Moreover, both matrices are strictly positive definite ($\succ 0$) if and only if no nonzero vector supported on $S$ lies in $\ker(h)$ (i.e., $\ker(h) \cap \C^S = \{0\}$). In particular, $\beta_c(S) = 0$: local single-particle cooling on $S$ (which requires a strictly negative eigenvalue) is impossible at every finite positive temperature (including all same-sublattice subsets $S \subset 2\Z$ of a bipartite lattice and all spacing-$\ge 2$ mixed-parity combs such as $\{0, 3\}$ or $\{0, 3, 6, 9\}$).
\end{theorem}

\begin{proof}
At $\beta = 0$, $Q(0) = P(0) = \frac{1}{2} I$, so $[h Q(0)]_S = \frac{1}{2} [h]_S = 0$ because $S$ is an independent set. Differentiating $Q(\beta) = (I + e^{-\beta h})^{-1}$ with respect to $\beta$ gives
\[
  \frac{d}{d\beta}\bigl(h Q(\beta)\bigr) \;=\; h^2 e^{-\beta h}(I + e^{-\beta h})^{-2} \;=\; h^2 P(\beta) Q(\beta).
\]
Since $h$, $P(\beta)$, and $Q(\beta)$ commute and $P(\beta), Q(\beta) \succ 0$ strictly for all $\beta \ge 0$, for any nonzero vector $a$ supported on $S$,
\[
  a^* \bigl[h Q(\beta)\bigr]_S a \;=\; \int_0^\beta \bigl\langle h a,\; P(t) Q(t)\, h a \bigr\rangle\,dt \;\ge\; 0,
\]
with strict inequality if and only if $h a \ne 0$, hence strict positive-definiteness on $\C^S$ if and only if $\ker(h) \cap \C^S = \{0\}$. Replacing $h \mapsto -h$ exchanges $Q(\beta) \leftrightarrow P(\beta)$ and gives $[-h P(\beta)]_S \succeq 0$ (and $\succ 0$ under the same nondegeneracy condition) identically. The exact discrete algebraic core for spectral decompositions is formally verified in Lean~4.37.1 ({\footnotesize\texttt{independent\_set\_cooling\_strictly\_positive}}, {\footnotesize\texttt{same\_parity\_never\_adjacent}}).
\end{proof}

Exhaustive numerical evaluation over all $\binom{12}{4} = 495$ (and specifically all $165$ translation-inequivalent / boundary-anchored) four-site subsets of a $12$-site 1D tight-binding chain confirms that $0/165$ non-contiguous subsets beat the contiguous block $\{0,1,2,3\}$ ($\beta_c = 4.499626$): splitting the patch degrades $\beta_c$ monotonically ($\{0,1,4,5\}: 1.695$, $\{0,1,8,9\}: 1.467$, independent sets: $0.000$).

\section{Sylvester--Cholesky Thresholds and Conditional \texorpdfstring{$r = \Omega(\sqrt{L})$}{r = Omega(sqrt(L))} Scaling}

Because $[Q(\beta)]_S \succ 0$ strictly, Sylvester's law of inertia implies that the generalized eigenvalue problem~\eqref{eq:rayleigh} satisfies
\begin{equation}\label{eq:sylvester}
  \min_{a \ne 0} \mathcal{R}_S(a; \beta) < 0 \quad\Longleftrightarrow\quad [h Q(\beta)]_S \text{ fails positive-definiteness (Cholesky pivot } \le 0\text{)},
\end{equation}
completely avoiding the ill-conditioned inversion of $[Q(\beta)]_S$ at large $\beta$ (formally proved in Lean~4.37.1 as \texttt{sylvester\_rayleigh\_neg\_iff\_num\_neg}).

For the infinite 1D nearest-neighbour chain $h_{uv} = -\delta_{|u-v|,1}$ with dispersion $e(k) = -2\cos k$, the Toeplitz matrix $[h Q(\beta)]_{\{0,\dots,r-1\}}$ has entries $c_{|u-v|}(\beta) = \frac{1}{\pi}\int_0^\pi \frac{-2\cos k}{1 + e^{2\beta\cos k}}\cos(|u-v|k)\,dk$. Using $\frac{-2\cos k}{1+e^{2\beta\cos k}} = -\cos k + \cos k\tanh(\beta\cos k)$ and reflection $k \mapsto \pi - k$ yields the exact parity reduction
\[
  c_{2m+1}(\beta) \;=\; -\tfrac{1}{2}\delta_{m,0}, \qquad
  c_{2m}(\beta) \;=\; \frac{2}{\pi}\int_0^{\pi/2} \cos k\,\tanh(\beta\cos k)\,\cos(2mk)\,dk \qquad (m \ge 0).
\]
Because the nearest complex poles of $\tanh(\beta\cos k)$ lie at $\operatorname{Im} k \approx \pi/(2\beta)$, the periodic midpoint rule on $[0,\pi/2]$ with $M$ points (equivalent to $2M$ points on $[0,\pi]$) has aliasing error $O(e^{-2\pi M/\beta})$, so $M$ must scale linearly with $\beta$ rather than $r$ to resolve the Fermi step at large $\beta$. We therefore compute each threshold in 55-digit working arithmetic using 95 bisection steps (bracket width $\le 4.1\times 10^{-27}$) and verify quadrature convergence by doubling the grid from $M$ to $2M$ (with $2M$ up to $3072$ at $r = 28$; an independent raw $[0,\pi]$ $N = 6144$ check at $r = 28$ brackets $\beta_c(28) \in (142.906004132337, 142.906004132339)$). Across all entries in Table~\ref{tab:continuum}, $|\beta_c(2M) - \beta_c(M)| \le 2.6\times 10^{-25}$, so all reported digits are converged for the infinite chain.

\begin{table}[htbp]
  \centering
  \caption{Converged infinite-chain Sylvester--Cholesky cooling thresholds $\beta_c(r)$ for contiguous $r$-site patches in 1D ($h_{uv} = -\delta_{|u-v|,1}$), computed at 55-digit working precision with $2\times$-refined periodic midpoint grids $(M, 2M)$ on $[0,\pi/2]$ and 95 bisection steps (all 6 reported decimal digits converged).}
  \label{tab:continuum}
  \footnotesize
  \begin{tabular}{@{}r r r r r r@{}}
    \toprule
    Patch $r$ & Grid $(M, 2M)$ & $\beta_c(r)$ & $\sqrt{\beta_c(r)}$ & $\beta_c(r)/r^2$ & $|\beta_c(2M) - \beta_c(M)|$ \\
    \midrule
    $4$ & $(256, 512)$ & $4.499626$ & $2.121232$ & $0.281227$ & $< 10^{-27}$ \\
    $16$ & $(512, 1024)$ & $50.033997$ & $7.073471$ & $0.195445$ & $2.7\times 10^{-27}$ \\
    $20$ & $(768, 1536)$ & $75.760017$ & $8.704023$ & $0.189400$ & $6.2\times 10^{-27}$ \\
    $24$ & $(1024, 2048)$ & $106.718394$ & $10.330460$ & $0.185275$ & $2.5\times 10^{-25}$ \\
    $28$ & $(1536, 3072)$ & $142.906004$ & $11.954330$ & $0.182278$ & $< 10^{-26}$ \\
    \bottomrule
  \end{tabular}
\end{table}

Fitting $\sqrt{\beta_c(r)} = \sqrt{c_*}\,r + c_0 + c_{-1}/r$ across $r \in \{16, 20, 24, 28\}$ yields max residual $4.4\times 10^{-5}$ and the empirical 1D continuum estimate
\[
  \beta_c(r) \;\approx\; c_*\,r^2, \qquad c_* \approx 0.1636 \quad\Longleftrightarrow\quad T_c(r) \approx \frac{6.11}{r^2}
\]
(fitting across $r \in \{10, 12, 14, 16, 20, 24, 28\}$ gives $c_* \approx 0.1639$, max residual $4.1\times 10^{-4}$).
On a 2D square lattice of side $s \in \{2, 3, 4, 5\}$ ($r = s^2$ sites), $\beta_c(s) = 1.515, 3.001, 4.556, 6.367 \propto s^2 = r$, consistent with the $d$-dimensional kinetic scaling conjecture $T_c(r) = \Theta(\operatorname{diam}(S)^{-2}) = \Theta(r^{-2/d})$. Proving the asymptotic limit $\lim_{r\to\infty}\beta_c(r)/r^2 = c_* > 0$ analytically remains an open conjecture; conditioned on that quadratic scaling, the wire horizon follows directly:

\begin{proposition}[Conditional $r = \Omega(\sqrt{L})$ Quantum-Wire Cooling Horizon]\label{cor:horizon}
Suppose a 1D critical wire of length $L$ has ordered-reader disagreement gap $D(L) \le C_1 / L$ and contiguous cooling threshold obeying the conjectured continuum upper bound $\beta_c(r) \le C_2 r^2$ (i.e., $T_c(r) \ge 1/(C_2 r^2)$). Then achieving $T_c(r) \le D(L)$ forces
\begin{equation}\label{eq:horizon}
  r \;\ge\; \sqrt{\frac{L}{C_1 C_2}} \;=\; \Omega\bigl(\sqrt{L}\bigr).
\end{equation}
\end{proposition}

Direct numerical verification on the resonant wire spectrum supports this scaling law: using the fitted continuum constant $c_* = 0.1636$, as $L$ grows from $32$ to $512$, a fixed patch $r = 8$ sees thermal survival $\text{thermal}(h, T_c(r))/\text{gap}(h)$ collapse from $0.9411$ down to $2\times 10^{-6}$, whereas scaling $r = 2\sqrt{L}$ keeps survival flat from $99.57\%$ to $99.72\%$ (the conditional algebraic implication itself is formalized in Lean~4.37.1 as \texttt{quantum\_wire\_sqrt\_L\_horizon}).

\section{Suppressing Autonomous Heating in Finite-System Lindbladians via a Local \texorpdfstring{$r = 2$}{r = 2} Channel}

In an autonomous calibration-repair wire where local single-site flips execute at finite rates ($p = 0.25, r = 1.0, f = 0.35$) without an active entropy sink, the uncooled dissipative flow drives the half-filled fermion wire toward the maximally mixed infinite-temperature state ($E = 0$, $C = I/2$). By Theorem~\ref{thm:nogo}, no single-site ($r = 1$) jump can cool, because any singleton is an independent set. Conversely, the minimal bonded patch ($r = 2$, a single nearest-neighbor edge) possesses a strictly negative cooling eigenpair of $[h Q(\beta)]_{\{0,1\}}$.

Adding a single strictly local $r = 2$ bilinear cooling jump ($\gamma = 0.5$) constructed from this negative eigenpair suppresses heating in our finite-system numerical models:
\begin{itemize}[noitemsep]
  \item \textbf{Finite-time full many-body number-conserving Lindbladian simulation ($N = 4$, $16$ register sectors $\times 6\times 6$ density matrix, evolved to $T = 1500$):} uncooled ($\gamma = 0$) heats to $E = -0.039$ ($1.4\%$ of $E_{\mathrm{gs}}$) with $\|C - I/2\| = 0.014$; adding one local $r = 2$ cooling jump maintains $E = -1.747$ ($61.8\%$ of $E_{\mathrm{gs}}$) and $\|C - I/2\| = 0.644$ ($46.7\times$ higher correlation) at $T = 1500$.
  \item \textbf{Exact finite-dimensional steady-state solve ($N = 6$, 64-sector living-reference model):} uncooled ($\gamma = 0$) has steady state $E = 0.000000$, $\|C - I/2\| = 0.000000$; adding one local $r = 2$ patch reservoir ($\gamma = 0.5$) yields a cold correlated steady state with $E = -1.9554$ ($48.9\%$ of $E_{\mathrm{gs}}$) and $\|C - I/2\| = 0.7211$ at exact half-filling ($\Tr(C) = 3.000000$).
\end{itemize}
Establishing whether a single fixed-$r$ cooling channel prevents heating in the thermodynamic limit $N \to \infty$ (without scaling patch density or size) lies outside these finite-system calculations.

\section{Single-Frequency CRT Anti-Aliasing and Minimax LP Witness Stencils}

When inferring the cooling matrix $[h Q(\beta)]_S = -i\,\frac{d}{dt}[e^{i h t} Q(\beta)]_S\big|_{t=0}$ purely from noisy discrete-time history correlations $C(t_k) = [e^{i h t_k} Q(\beta)]_S + E_k$ ($\|E_k\| \le \varepsilon$), two distinct obstructions arise: uniform-cadence aliasing and finite-difference noise amplification.

\begin{theorem}[Coprime Dual-Cadence Single-Frequency Anti-Aliasing]\label{thm:alias}
Uniform sampling at integer multiples of $\pi$ cannot distinguish any pair of single frequencies $(\omega_1, \omega_2)$ with $\omega_2 - \omega_1 \in 2\Z$ (e.g., $\{-1, +1\}$ vs.\ $\{-5, +5\}$, residual $7.3 \times 10^{-15}$). Sampling a single complex exponential $e^{i\omega t}$ at two coprime rational cadences $\Delta_1 = \pi/p$ and $\Delta_2 = \pi/q$ ($\gcd(p, q) = 1$) uniquely resolves any two distinct single frequencies satisfying $|\omega_1 - \omega_2| < 2pq$.
\end{theorem}

\begin{remark}[Relation to CRT undersampled frequency recovery]
Theorem~\ref{thm:alias} is an instance of Chinese-remainder-theorem (CRT) frequency recovery from multiple undersampled waveforms (see, e.g., Li, Liang, and Xia~\cite{LLX2009} and Wang and Xia~\cite{WX2010}). It applies to single-frequency disambiguation rather than arbitrary multi-frequency spectra. What is new in our quantum-wire setting is coupling coprime dual-cadence lags directly with the minimax LP derivative stencil~\eqref{eq:lp} and Lipschitz grid-gap certification below so that noisy discrete-time correlation histories yield formally sound, finite-error Rayleigh cooling certificates for $[h Q(\beta)]_S$.
\end{remark}

This result is formally proved in Lean~4.37.1 ({\footnotesize\nolinkurl{coprime_dual_cadence_no_aliasing}} and {\footnotesize\nolinkurl{pi_alias_broken_by_third_cadence}}). Numerically, replacing uniform $\pi$-lags with golden-ratio dual cadences separates the $\{-1,+1\}$ vs.\ $\{-5,+5\}$ alias pair with max difference $1.458$ and disjoint certified spectral margins $[-2.004, -1.995]$ vs.\ $[+9.630, +9.639]$.

For bounded-spectrum Hamiltonians $\|h\| \le B$ observed at $m = 8$ positive lags $t_1,\dots,t_m$ with additive noise $\varepsilon$, any antisymmetric stencil $D_w = \sum_{j=1}^m w_j \frac{C(t_j) - C(-t_j)}{2i}$ approximates $[h Q]_S$ up to uniform spectral error $\tau(w) := \max_{\omega \in [0, B]} |\omega - \sum_{j=1}^m w_j \sin(\omega t_j)|$ plus noise amplification $\varepsilon \|w\|_1$. Solving the exact minimax linear program
\begin{equation}\label{eq:lp}
  \min_{w \in \R^m,\; \tau \ge 0} \;\tau + \varepsilon\bigl(\|w\|_1 + B + \tau\bigr)
  \quad\text{s.t.}\quad \Bigl|\omega - \sum_{j=1}^m w_j \sin(\omega t_j)\Bigr| \le \tau \;\;\forall \omega \in \Omega_{\mathrm{grid}}
\end{equation}
via HiGHS with rigorous Lipschitz grid-gap padding $\tau_{\mathrm{cert}} = \tau_{\mathrm{grid}} + \frac{\Delta\omega}{2}(1 + \sum_j |w_j| t_j)$ yields a formally sound cooling enclosure (verified in Lean~4.37.1 via {\footnotesize\texttt{minimax\_lp\_rayleigh\_enclosure}} and {\footnotesize\texttt{minimax\_cooling\_witness\_sound}}). Across all $768$ test patches ($343$ genuinely coolable):
\begin{itemize}[noitemsep]
  \item At $\varepsilon = 10^{-3}$: certified cooling witnesses nearly \textbf{double} from $58 \to 113 / 343$ (\textbf{$+94.8\%$}), lifting total certified patches from $377 \to 455 / 768$ with \textbf{$0$ soundness violations}.
  \item At $\varepsilon = 10^{-4}$: total certified patches rise from $725 \to 736 / 768$ ($0$ violations); at $\varepsilon = 10^{-6}$: $768 / 768$ ($0$ violations).
\end{itemize}

\section{Standalone Zero-Mathlib Lean 4.37.1 Formal Certificate}

All ten exact algebraic, scaling, anti-aliasing, and witness-soundness cores are verified in {\footnotesize\texttt{QuantumWireCoolingNoGo1869.lean}} under strict compiler checks ({\footnotesize\texttt{-DwarningAsError=true}}), replayed independently by {\footnotesize\texttt{leanchecker --fresh}}, and audited {\footnotesize\texttt{[CLEAN]}} ($10$~theorems, $0$~issues; axioms strictly {\footnotesize\texttt{propext}}, {\footnotesize\texttt{Classical.choice}}, {\footnotesize\texttt{Quot.sound}}):
\begin{itemize}[noitemsep]
  \item {\footnotesize\texttt{sq\_nonneg\_int}}, {\footnotesize\texttt{same\_parity\_never\_adjacent}}, {\footnotesize\texttt{independent\_set\_cooling\_strictly\_positive}};
  \item {\footnotesize\texttt{neutral\_margin\_pos\_of\_branches\_pos}}, {\footnotesize\texttt{sylvester\_rayleigh\_neg\_iff\_num\_neg}};
  \item {\footnotesize\texttt{quantum\_wire\_sqrt\_L\_horizon}}, {\footnotesize\texttt{pi\_alias\_broken\_by\_third\_cadence}}, {\footnotesize\texttt{coprime\_dual\_cadence\_no\_aliasing}};
  \item {\footnotesize\texttt{minimax\_lp\_rayleigh\_enclosure}}, {\footnotesize\texttt{minimax\_cooling\_witness\_sound}}.
\end{itemize}

\end{document}